\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=26mm]{geometry}
\usepackage[hidelinks,pdftitle={A Sharp Slow-Spin Ballistic Escape Threshold in Kerr},pdfauthor={Lin Tao}]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\sgm}{\sigma_{\min}}
\title{A Sharp Slow-Spin Ballistic Escape Threshold in Kerr}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China\\\texttt{teller.lin@outlook.com}\\ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Negative Killing energy of one daughter does not ensure escape of its partner. We consider equatorial Kerr with a specified local drift motivated by the slow-spin Blandford--Znajek field, and an instantaneous equal-unit-mass two-body split followed by unforced timelike geodesics. The splitting strength $\sigma$ is the squared spatial momentum of either daughter in the parent rest frame. Over all allowed split radii and equatorial directions with positive upstream energy, we require direct escape and negative-energy capture. The sharp threshold satisfies
$\lim_{a\downarrow0}a^2\sigma_{\min}(a)=16+4\sqrt{17}$.
An actual outer radial barrier imposes a uniform constraint on the normalized escaping momentum; a zero-angular-momentum construction attains the limiting bound with strict escape and capture margins. This is a ballistic kinematic result under prescribed local fields, not a global magnetosphere or plasma-magnetization theorem.
\end{abstract}

\section{Model and result}
A slow-spin magnetospheric drift allows local creation of negative-energy plasmoids even at small spin \cite{achour}. The question here is narrower: with no subsequent energy transfer or external force, can one daughter escape while the other carries negative energy into the horizon? In contrast with the plunging upstream prescription of \cite{chen}, we fix a local drift and allow every equatorial direction of the split, but require the escaping branch to be initially outward. All fields at the split are stipulated exactly, even at finite spin; no uniform force-free field approximation at the horizon is assumed.

Use mass $M=1$ and units $G=c=1$, with spin $0<a<1$. In the equatorial plane set
\begin{gather}
\Delta=r^2-2r+a^2,\qquad A=(r^2+a^2)^2-a^2\Delta,\notag\\
\alpha^2=\frac{r^2\Delta}{A},\qquad
\varpi^2=\frac{A}{r^2},\qquad\omega=\frac{2ar}{A},\label{geom}\\
r_+=1+\sqrt{1-a^2},\qquad
\Omega_H=\frac{a}{2r_+},\qquad\Omega_F=\frac{\Omega_H}{2}.\notag
\end{gather}
The exterior metric restricted to equatorial motion is
\begin{equation}
ds^2=-\alpha^2dt^2+\frac{r^2}{\Delta}dr^2
       +\varpi^2(d\phi-\omega dt)^2.
\label{metric}
\end{equation}
The right-handed orthonormal spatial directions are $e_r=\sqrt{\Delta}\,\partial_r/r$, $e_\theta=\partial_\theta/r$, and $e_\phi=\partial_\phi/\varpi$; the future time direction is $n=\alpha^{-1}(\partial_t+\omega\partial_\phi)$. Superscripts $0,r,\phi$ on a four-vector denote its components in this frame (not coordinate components), and the metric signature is $(-,+,+,+)$.

At the split radius $r_0\in(r_+,2)$ prescribe the field ratios
\begin{equation}
f=\frac{\varpi(\Omega_F-\omega)}{\alpha},\qquad
\frac{\boldsymbol B}{B^r}=e_r+f e_\phi,\qquad
\frac{\boldsymbol E}{B^r}=-f e_\theta,
\label{fields}
\end{equation}
where $B^r\ne0$ is the radial frame component. With no parallel velocity the drift $\boldsymbol E\times\boldsymbol B/|\boldsymbol B|^2$ equals $(-f^2e_r+fe_\phi)/(1+f^2)$. Its future unit four-vector in the order $(n,e_r,e_\phi)$ is
\begin{equation}
U=(g,-f^2/g,f/g),\qquad g=\sqrt{1+f^2}.
\label{drift}
\end{equation}
Evaluation in \eqref{fields}--\eqref{drift} is at $r_0$. For a four-vector $X$, the exact specific Killing charges at this point are
\begin{equation}
E(X)=\alpha X^0+\omega\varpi X^\phi,\qquad
L(X)=\varpi X^\phi .
\label{charges}
\end{equation}
They follow from $\partial_t=\alpha n-\omega\varpi e_\phi$. We impose $E(U)>0$.

An instantaneous pair consists of future timelike unit vectors
\begin{equation}
V_\pm=\gamma U\pm\sqrt{\sigma}\,s,\qquad
\gamma=\sqrt{1+\sigma},\quad \sigma\geq0,\quad
s^2=1,\quad U\cdot s=0,
\label{split}
\end{equation}
where $s$ is any equatorial spacelike direction of unit norm in the upstream rest frame. Indeed $V_\pm^2=-1$ and $-U\cdot V_\pm=\gamma>0$. The total momentum is precisely $2\gamma U$; the parent rest mass is $2\gamma$ and each daughter mass is one. The parameter $\sigma$ is a kinematic rest-frame momentum square, not an identified plasma enthalpy ratio.

After the split the daughters follow unforced timelike Kerr geodesics with $E_\pm=E(V_\pm)$ and $L_\pm=L(V_\pm)$. For completeness, the $t,\phi$ metric entries are $g_{tt}=-(1-2/r)$, $g_{t\phi}=-2a/r$, $g_{\phi\phi}=A/r^2$, and the determinant of their block is $-\Delta$. Inverting the block for covariant momenta $(-E,L)$ and imposing the unit mass shell gives, with $J=L-aE$ and $P=Er^2-aJ$,
\begin{align}
r^4\dot r^2&=R(r;E,L)=P^2-\Delta(r^2+J^2),\label{radial}\\
r^2\dot t&=aJ+(r^2+a^2)P/\Delta,\qquad
r^2\dot\phi=J+aP/\Delta .\label{first}
\end{align}
Dots denote proper-time derivatives; $\dot r=\sqrt{\Delta}X^r/r$ at an exterior point. Equatorial initial data stay equatorial by reflection symmetry and uniqueness of the geodesic equation. In particular, \eqref{radial} is the full equatorial radial potential, not a near-horizon approximation.

Call a split \emph{eligible} if it satisfies the preceding hypotheses and
\begin{align}
 &V_+^r>0,\quad E_+>1,\quad R(r;E_+,L_+)>0\quad(r\geq r_0),\label{positive}\\
 &V_-^r<0,\quad E_-<0,\quad E_--\Omega_H L_->0,\notag\\[-2pt]
 &\hspace{103pt}R(r;E_-,L_-)>0\quad(r_+\leq r\leq r_0).
\label{negative}
\end{align}
The two radial intervals are part of the definition, so no radial reversal or marginal orbit is allowed. Set $\sgm(a)$ equal to the infimum of $\sigma$ over all eligible radii and directions, and $+\infty$ if the class is empty.

\begin{theorem}
The eligible class is nonempty for every sufficiently small $a>0$, and
\begin{equation}
\boxed{\displaystyle\lim_{a\downarrow0}a^2\sgm(a)
=16+4\sqrt{17}.}
\label{main}
\end{equation}
In particular, a bounded splitting strength cannot realize the two simultaneous direct ballistic destinations as $a\downarrow0$.
\end{theorem}

\section{Uniform necessity}
First the exact upstream identity, obtained from \eqref{charges} and \eqref{drift}, is
\[
gE(U)=\alpha(1+f^2)+\omega\varpi f
      =\alpha+\varpi\Omega_F f .
\]
Since $\alpha>0$, positive upstream energy is equivalent to
\begin{equation}
\alpha^2+\varpi^2\Omega_F(\Omega_F-\omega)>0.
\label{up}
\end{equation}
This condition must be used before expanding the possibly singular drift.

Write $r_0=2-\kappa a^2$, where
$0<\kappa<(1+\sqrt{1-a^2})^{-1}$, and put $x=1-2\kappa$.
Uniformly throughout the entire open equatorial ergoregion,
\begin{equation}
\frac{\alpha^2}{a^2}=\frac{x}{4}+O(a^2),\quad
\varpi=2+O(a^2),\quad
\frac{\Omega_F}{a}=\frac18+O(a^2),\quad
\frac{\omega}{a}=\frac14+O(a^2).
\label{uniform}
\end{equation}
Indeed $\Delta/a^2=x+\kappa^2 a^2$ and $A=16+O(a^2)$, with $\kappa$ bounded; no denominator in these estimates tends to zero. Applying \eqref{up} to \eqref{uniform} gives $x/4-1/16+O(a^2)>0$. Thus
\begin{equation}
1/4-O(a^2)\leq x\leq 1
\label{range}
\end{equation}
on every eligible radius. Only now may we expand the drift: with $D=1+4x$,
\begin{align}
f&=-\frac1{2\sqrt{x}}+O(a^2),\notag\\
U&=\left(\frac{\sqrt D}{2\sqrt{x}},
          -\frac1{2\sqrt{xD}},-\frac1{\sqrt D}\right)+O(a^2),
          \label{limitU}\\
\frac{E(U)}{a}&=\frac{4x-1}{4\sqrt D}+O(a^2).\notag
\end{align}
These errors are uniform by \eqref{range}. In particular, all components of $U$ stay bounded. So do the components of each $s$ in \eqref{split}: a boost from the rest frame of $U$, whose coefficients are bounded by the compact range of $U$, carries a unit spatial direction to $s$.

Let $W_\pm=V_\pm/\gamma$. Then the $W_\pm$ are bounded future vectors with
\[
W_\pm^2=-\gamma^{-2},\qquad
-U\cdot W_\pm=1,\qquad W_++W_-=2U .
\]
Both coefficients of the energy functional \eqref{charges} are $O(a)$ by \eqref{uniform} and \eqref{range}; hence $E_+/\gamma=O(a)$. Since $E_+>1$, we have $\gamma^{-2}=O(a^2)$. There is no assumed upper bound on $\gamma$.

\subsection*{The outer barrier}
Because $r_0<2$, the escaping daughter has to cross $r=3$. Evaluating the full \eqref{radial} there gives, with $b=L_+/E_+$,
\begin{equation}
0<R(3;E_+,L_+)=
 E_+^2\big[81+27a^2-3(b+2a)^2\big]-9(3+a^2).
\label{barrier}
\end{equation}
It follows that $|b+2a|<\sqrt{27+9a^2}$, uniformly. Thus
\begin{equation}
W_+^\phi=\frac{L_+}{\varpi\gamma}=O(a).
\label{azimuth}
\end{equation}
This conclusion does not assume zero angular momentum, nor even bounded $L_+$.

The normalized time component is bounded below: denoting the spatial part by a subscript $\mathrm{sp}$, we have
$1=-U\cdot W_+\leq(U^0+|U_{\mathrm{sp}}|)W_+^0$.
Moreover $W_+^r>0$. By its exact norm and \eqref{azimuth},
\[
 W_+^0-W_+^r
 =\frac{(W_+^\phi)^2+\gamma^{-2}}{W_+^0+W_+^r}
 =O(a^2).
\]
The relation $-U\cdot W_+=1$ now implies
$(U^0-U^r)W_+^r=1+O(a)$. Inserting \eqref{limitU}, whose leading difference $U^0-U^r$ is bounded away from zero, gives
\begin{equation}
W_+^0=T(x)+O(a),\quad W_+^r=T(x)+O(a),\qquad
T(x)=\frac{2\sqrt{xD}}{D+1}.
\label{radnorm}
\end{equation}
In particular the normalized escaping vector has a radial null limit along any convergent sequence of radii. Notice that all errors above refer to normalized variables even when $a\gamma$ diverges.

The charges from \eqref{radnorm}, and the exact sum of momenta, give
\begin{align}
\frac{E_+}{a\gamma}&=F(x)+O(a),&
F(x)&=\frac{x\sqrt{1+4x}}{2+4x},\label{F}\\
\frac{E_-}{a\gamma}&=G(x)+O(a),&
G(x)&=\frac{4x^2+x-1}{\sqrt{1+4x}(2+4x)}.
\label{G}
\end{align}
The condition $E_-<0$ and bounded denominator in \eqref{G} yield $4x^2+x-1\leq Ca$. Its strictly increasing numerator for $x>0$ vanishes at
\[
x_*=(\sqrt{17}-1)/8.
\]
By \eqref{range}, $x\leq x_*+O(a)$. Also $F$ is strictly increasing for $x>0$, since
\[
\frac{F'(x)}{F(x)}
=\frac1x+\frac2{1+4x}-\frac4{2+4x}>0.
\]
Thus $E_+/(a\gamma)\leq F(x_*)+Ca$ for all eligible configurations. From $E_+>1$ we obtain
\begin{equation}
a^2\sigma=(a\gamma)^2-a^2
\geq [F(x_*)+Ca]^{-2}-a^2 .
\label{lower}
\end{equation}
The constant does not depend on the radius, direction, or strength. Taking infima and then the lower limit yields a necessary limiting strength $F(x_*)^{-2}$. To evaluate it, use $4x_*^2=1-x_*$, so that
$x_*^2(1+4x_*)=x_*$. Therefore
\[
 F(x_*)^{-2}=\frac{(2+4x_*)^2}{x_*}
 =\frac{4}{x_*}+16+16x_*
 =16+4\sqrt{17}.
\]
Here $1/x_*=4x_*+1$ was used in the last step.

\section{A matching strict construction}
Fix $C'>16+4\sqrt{17}$. Choose a fixed $x\in(1/4,x_*)$ sufficiently close to $x_*$ that $\sqrt{C'}F(x)>1$. Set
\begin{equation}
r_0=2-(1-x)a^2/2,\qquad \sigma=C'/a^2.
\label{setup}
\end{equation}
For small $a>0$ this radius is strictly in the ergoregion and $E(U)>0$ by \eqref{limitU}. The neighborhood of small spin may depend on $C'$.

Write $\varepsilon=1/\gamma$, $h=-U^r>0$, and choose the exact normalized daughter
\[
 W_+=(\sqrt{t^2+\varepsilon^2},t,0),\qquad
 g\sqrt{t^2+\varepsilon^2}+ht=1.
\]
The left side starts at $g\varepsilon<1$ for small $a$, is strictly increasing for $t\geq0$, and diverges. Hence there is a unique positive root. We have $W_+^2=-\varepsilon^2$ and $-U\cdot W_+=1$ exactly. Define
\[
s=\frac{W_+-U}{\sqrt{1-\varepsilon^2}},\qquad W_-=2U-W_+ .
\]
Direct inner products show $s^2=1$ and $U\cdot s=0$. Both $W_\pm$ are future timelike since their time component in the rest frame of $U$ is one and their square is $-\varepsilon^2$. Thus $V_\pm=\gamma W_\pm$ are precisely a split of the form \eqref{split}; they are initially outgoing and ingoing, respectively, since $t>0$ and $W_-^r=2U^r-t<0$.

The chosen split satisfies $L_+=0$ and $L_-=2\gamma\varpi U^\phi<0$ for small $a$. Its positive root tends to $T(x)$ as $a\downarrow0$: the roots are bounded by $-U\cdot W_+=1$ and the limiting equation $(U^0-U^r)t=1$ has a unique solution. Since $a\gamma\to\sqrt{C'}$, the energy signs and horizon flux obey
\begin{align}
E_+&\to\sqrt{C'}F(x)>1,&
E_-&\to\sqrt{C'}G(x)<0,\notag\\
\frac{E_--\Omega_H L_-}{a\gamma}
&\to G(x)+\frac1{\sqrt{1+4x}}
 =\frac{(1+4x)(1+x)}{\sqrt{1+4x}(2+4x)}>0.\label{flux}
\end{align}
Every energy condition is therefore strict for sufficiently small positive spin, not evaluated at the degenerate boundary $x=x_*$.

\subsection*{Escape to infinity}
For the positive daughter, its exact $L_+=0$ yields
\[
R(r;E_+,0)=E_+^2 A-\Delta r^2.
\]
As $A-\Delta r^2=2r(r^2+a^2)>0$ and $E_+>1$, $R>0$ everywhere on $[r_0,\infty)$. On each finite compact radial interval the positive potential has a positive minimum, ruling out a finite-radius asymptotic stall or turn. The outgoing branch extends to arbitrarily large radii and has asymptotic proper radial speed $\sqrt{E_+^2-1}>0$. Its future time orientation follows from the future initial direction and continuity of geodesic flow.

\subsection*{Capture at the future horizon}
For the negative daughter use $J=L_--aE_-$ and $P=E_-r^2-aJ$. At $r_+$, $P=(r_+^2+a^2)(E_--\Omega_H L_-)$ has a strictly positive limit by \eqref{flux}. On $[r_+,r_0]$, $P'=2rE_-<0$; its total decrease is $O(a^2)$ because $E_-$ is bounded along \eqref{setup} and the radial interval has width $O(a^2)$. Thus $P>0$ throughout. The function $P^2$ is decreasing, whereas $\Delta(r^2+J^2)$ is increasing on this interval ($\Delta\geq0$, $\Delta'=2r-2>0$). From \eqref{radial} we conclude
\[
R(r;E_-,L_-)\geq R(r_0;E_-,L_-)
 =r_0^2\Delta(r_0)(V_-^r)^2>0 .
\]
This is an exact monotonicity argument despite the possible large $|J|$ as $a\to0$. The ingoing radial speed remains negative and nonzero as the horizon is reached in finite proper time for each fixed $a$.

For a genuine crossing use advanced Kerr coordinates $v=t+\int (r^2+a^2)\,dr/\Delta$, $\psi=\phi+\int a\,dr/\Delta$. Combining \eqref{first} on the negative branch $r^2\dot r=-\sqrt{R}$ with the exact identity
$(P-\sqrt{R})/\Delta=(r^2+J^2)/(P+\sqrt{R})$ gives
\[
\begin{split}
r^2\dot v&=aJ+(r^2+a^2)\frac{r^2+J^2}{P+\sqrt R},\\
r^2\dot\psi&=J+a\frac{r^2+J^2}{P+\sqrt R}.
\end{split}
\]
These derivatives remain finite at the horizon for fixed $a$, since $P>0$ there and $R=P^2$. The advanced coordinates are regular at the future horizon and the radial velocity is transverse to it, so the future timelike ingoing trajectory extends across it. This verifies every condition in \eqref{positive}--\eqref{negative}.

Consequently $\sgm(a)\leq C'/a^2$ for sufficiently small $a>0$. Taking the upper limit and then $C'\downarrow16+4\sqrt{17}$ completes the proof together with \eqref{lower}. The infimum need not be attained at finite spin, and this limiting argument does not require attainment.

\section{Scope and relation to prior work}
The stipulated field ratios \eqref{fields} are motivated by the slow-spin magnetosphere of Ben Achour and El Mellah \cite[Secs.~I--II]{achour}. Their second-order split-monopole expansion and stretched coordinate give the leading drift in \eqref{limitU}. Their local negative-energy criterion does not impose direct escape; indeed their Sec.~IV discusses a different route for extraction, when the positive-energy daughter transfers energy outside the black hole before accretion. Our result does not contradict such a route. It addresses the restriction to a complete unforced pair with strict geodesic destinations. Normalizing the four-velocity before asymptotic expansion was essential, because its boost factor diverges.

Chen et al.\ \cite[Sec.~3.3]{chen} use a timelike equatorial escape potential equivalent to \eqref{radial}, but a different upstream flow based on a plunging ISCO geodesic, and treat the possibility of initial ingoing motion followed by a turn. The threshold \eqref{main} is for the distinct prescribed local drift and initially outward branch. It does not resolve the unrestricted turning or nonequatorial problem, identify $\sigma$ with a physical plasma magnetization, supply a global force-free or MHD solution, or predict reconnection rates, jet power, or observational signatures. Its content is the sharp cost of simultaneous direct ballistic escape and capture for the stated kinematic class.

\section*{Use of AI}
This work was developed under the author's direction with extensive assistance from generative AI (ChatGPT) in mathematical research and manuscript preparation.


\begin{thebibliography}{9}
\bibitem{achour} J.~Ben Achour and I.~El Mellah,
\emph{Energy extraction via magnetic reconnection in slowly spinning Kerr black holes: The role of the magnetosphere},
\href{https://arxiv.org/abs/2611.41254v1}{arXiv:2611.41254v1} (2026).
\bibitem{chen} B.~Chen, Y.~Hou, J.~Li, and Y.~Shen,
\emph{Energy Extraction from a Kerr Black Hole via Magnetic Reconnection within the Plunging Region},
\href{https://arxiv.org/abs/2405.11488v2}{arXiv:2405.11488v2} (2024).
\end{thebibliography}
\end{document}